\documentclass[11pt]{article}
\usepackage[margin=1in,letterpaper]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\author{Eric Dwares}
\date{27 December 2026}
\title{Lower bounds for triple coverings from Fano plane links}
\begin{document}
\maketitle
\begin{abstract}
We prove that \(C(7m+1,3m+1,3)\) is at least 18 for \(m\ge3\)
and at least 19 for \(m\ge6\). A point of degree seven determines
a Fano plane with each point replaced by \(m\) copies. We count triples
missed by this plane. At 43 points we use a second such link to bound
four blocks more sharply. At 22 points we show that six points of
degree seven force a second Fano plane on seven pairs of points.
The bounds improve eight cases of the Horsley--Singh incidence bound.
\end{abstract}

\section{Introduction}
Write \(C(v,k,3)\) for the fewest blocks of size \(k\) on a set of
\(v\) points needed to cover every triple. Repeated blocks are allowed,
and degrees count occurrences. Throughout, \(m\ge3\) is an integer,
\(v=7m+1\) and \(k=3m+1\).

\begin{theorem}\label{main}
We have \(C(v,k,3)\ge18\) for \(m\ge3\) and \(C(v,k,3)\ge19\)
for \(m\ge6\).
\end{theorem}

Horsley and Singh \cite[Theorem 18(a)]{HS} with \(s=1\), \(b_1=7\),
\(b_2=3\) and \(d=0\) give
\[
 \ceil{\frac{v(8-21/k)}{k-2}}.
\]
Theorem~\ref{main} raises this bound by one in the eight cases below.
At \(m=5\) and for \(m\ge12\) the displayed formula already gives
18 and 19, respectively.
\[
\begin{array}{c|rrrrrrrr}
 m&3&4&6&7&8&9&10&11\\
 (v,k)&(22,10)&(29,13)&(43,19)&(50,22)&(57,25)&(64,28)&(71,31)&(78,34)\\ \hline
 \text{Prior}&17&17&18&18&18&18&18&18\\
 \text{Here}&18&18&19&19&19&19&19&19
\end{array}
\]
We use the minimum-degree link approach of Gippini Requeijo
\cite{G}. Where a single link leaves enough room for the remaining
blocks, we compare links on their common block occurrences as in
\cite{D}. Our two boundary arguments use different consequences of
that agreement.

\section{The seven blocks through a point}
Suppose there is a covering with \(b=17\) or \(18\) blocks. We may
repeat a block to reach the size under consideration. Every pair lies
in at least \(\ceil{(v-2)/(k-2)}=3\) blocks. Thus every point has
degree at least \(\ceil{3(v-1)/(k-1)}=7\). Call a point of degree
seven \emph{light}. Counting incidences gives at least \(8v-bk\)
light points, namely \(5m-9\) for \(b=17\) and \(2m-10\) for \(b=18\).

The link at a point consists of its incident blocks with that point
deleted. The following classification also follows by identifying
points of equal support in the weighted covering of Hall, Horsley and
Stinson \cite[Lemma 4.6]{HHS}. We give a counting proof.

\begin{lemma}\label{link}
The link at a light point \(x\) consists of the seven lines of a
Fano plane with each point replaced by a class of size \(m\).
\end{lemma}
\begin{proof}
Each of the \(7m\) points occurs in exactly three of the seven link
blocks by the pair bound and the incidence sum. Write \(h\) for the
number of common blocks of a pair of points and \(r\) for the size of
the intersection of a pair of link blocks. Summing over the respective
unordered pairs gives
\[
 1\le h\le3,\qquad
 \sum(h-1)=7\binom{3m}{2}-\binom{7m}{2}=7m(m-1),
 \qquad\sum r=7m\binom32=21m.
\]
By convexity and double counting,
\[
 21\binom m2\le\sum\binom r2=\sum\binom h2
 \le\tfrac32\sum(h-1)=21\binom m2.
\]
Hence \(r=m\) throughout and \(h\in\{1,3\}\). Any two points in
the intersection of two blocks have the same three-block support.
Each support class is exactly such an intersection and has size \(m\).
There are seven classes, three per block, and each pair of distinct
classes belongs to precisely one block. These are the Fano incidences.
\end{proof}

\section{Triples missed by the link}
Fix a light point \(x\). The other \(b-7\) blocks must cover all
\((\binom73-7)m^3=28m^3\) triples from noncollinear classes.
Gardiner \cite{GO} uses a related count for projective planes of odd
order. The continuous estimate below is the Fano case of Kova\v cevi\'c's
bound for transitive matroids \cite[Theorem 3.1]{K}. The elementary
argument also gives an integer refinement.

For one block avoiding \(x\), let \(a_i\) be its counts in the seven
classes and \(f\) the number of these triples it covers. The three
lines through class \(i\) partition the other six classes into pairs.
Write \(p_i,q_i,r_i\) for the totals in those pairs. Then
\[
 3f=\sum_i a_i(p_iq_i+p_ir_i+q_ir_i)
 \le \tfrac13\sum_i a_i(k-a_i)^2.
\]
Since \(g(t)=t(k-t)^2\) has \(g''(t)=6t-4k<0\) on \([0,m]\),
we have \(f\le 7g(k/7)/9=4k^3/49\). For integer counts the sum
is largest when they differ by at most one, since transferring one
unit from a larger to a smaller count increases it whenever the gap
is at least two.

For \(b=17\) and \(m\ge5\), or \(b=18\) and \(m\ge7\), there is
a light point and
\[
 4(b-7)(3+1/m)^3<49\cdot28.
\]
Indeed this holds at the first value in each range and the left side
decreases. Thus the blocks avoiding \(x\) cannot cover \(28m^3\)
triples. For \(b=17\) and \(m=4\), we have \(9f\le6g(2)+g(1)=1596\),
so \(10f\le1770<1792\) even for a block maximizing \(f\).

\subsection{The case of 43 points}
Let \(m=6\) and \(b=18\). Here \(k=19\), and
\(9f\le5g(3)+2g(2)=4996\) gives \(f\le555\).
There are at least two light points \(x,y\). In the link at \(x\)
call the class of \(y\) class zero. The three blocks common to \(x,y\)
already meet each of the other five points of class zero three times
with \(y\). Thus a block containing \(y\) but avoiding \(x\) contains
only \(y\) from class zero.

Each such block intersects each common block in six points besides
\(y\), by Lemma~\ref{link} at \(y\). It therefore takes six from
each of the three pairs of classes through class zero. Write the two
counts in pair \(i\) as \(3+u_i,3-u_i\), with \(|u_i|\le3\).

The triples counted by \(f\) through \(y\) contribute \(3\cdot6^2=108\).
Those using both classes in a pair and a point of another pair
contribute \(12\sum_i(9-u_i^2)\). Among the eight choices of one class
per pair, the four collinear choices have the same binary parity.
Indeed changing one choice interchanges a line and a nonline by
uniqueness of the line through the two fixed classes. Expanding the
four products of the other parity gives \(108\pm4u_1u_2u_3\). Thus
\[
 f=540-12\sum_i u_i^2\pm4u_1u_2u_3\le540,
\]
since \(4|u_1u_2u_3|\le6(u_1^2+u_2^2)\).
Four of the eleven blocks avoiding \(x\) contain \(y\).
Together the eleven cover at most
\[
 4\cdot540+7\cdot555=6045<6048=28\cdot6^3
\]
of the required triples, a contradiction.

\section{The case of 22 points}
Suppose \(m=3\) and \(b=17\). We mark six light points, which exist
by the degree count. The geometry below is related to Gardiner's
argument for \(C(19,9,3)\) \cite[Sections 3--7]{G19}, where eight
light points give affine planes with seven directions. Here six marks
suffice to force two further points of each of seven types.

\subsection{The traces on the marks}
For any two marked points \(x,y\), the class of \(y\) in the link
at \(x\) contains two other points, called companions of the pair.
Both occur in all three common blocks. Since each meets either light
point just three times, their remaining occurrences lie among the
\(17-(7+7-3)=6\) blocks avoiding both. Each needs at least four
such occurrences. Their supports on these six blocks intersect in
at least two positions. Hence the companions meet at least five times
in total, and neither can be light by Lemma~\ref{link}. Consequently each triple
of marks lies in exactly one block.

Call a block marked if it contains at least one mark, and call its
intersection with the marks its trace. At any mark, the other five
marks occupy five distinct classes in its link. The two unused classes
lie on one common line, four lines contain just one of them, and two
lines contain neither. Hence the seven blocks at a mark have trace
sizes \(2,3,4\) with frequencies \(1,4,2\), respectively.
Summing over the six marks and dividing by trace size gives three
pairs, eight triples and three quadruples as traces.

Each mark misses just one quadruple, so their complements partition
the marks into pairs \(P,Q,R\). Each pair is in two quadruples, in
which it meets each other mark once. Its third occurrence must be a
pair trace by uniqueness of marked triples. The eight triple traces
are therefore all eight transversals of \(P,Q,R\).

\subsection{A second Fano plane}
On every marked block, a companion of \(x,y\) occurs exactly when
\(x\) and \(y\) have equal incidence indicators. This is already
proved for blocks meeting \(x\) or \(y\). For a third mark \(z\),
exactly \(7-3-3+1=2\) blocks through \(z\) avoid both. Only the
unique block through \(x,y,z\) accounts for an occurrence with \(z\)
among blocks meeting either root. The companion must therefore be in
both remaining blocks through \(z\), as claimed.

Label each pair \(P,Q,R\) by 0 and 1 within the pair. The equality
rule gives seven distinct supports on the fourteen marked blocks.
A pair within one part gives a type \(D\), present on the six pair
and quadruple traces. A pair from different parts \(I,J\) gives a
type \(IJ_e\), where \(e\) is the sum of the endpoint labels modulo
two. This type is present on the third part's pair trace, its
complementary quadruple and the four transversals with label sum
\(e\) on \(I,J\). Choose one representative pair of marks per type
and keep its two companions. The fourteen selected points are distinct
since the seven supports differ.

The types present on a marked block form one of the triples
\[
 \{D,IJ_0,IJ_1\}\quad\text{or}\quad
 \{PQ_e,PR_f,QR_g\},\qquad e+f+g=0\pmod2.
\]
Each pair of types determines exactly one such triple. Call these
seven triples lines.

\subsection{The three unmarked blocks}
Each selected point lies in six marked blocks and has degree at
least eight, so at most one unmarked block omits it. Each unmarked
block omits at least \(14-10=4\) selected points, of at least two
types. Let \(A,B,C\) be the respective sets of omitted types.

For distinct \(a\in A,b'\in B,c\in C\), choose an omitted point
of each indicated type in the respective block. The chosen points are distinct and each is omitted by its respective
block. No unmarked block covers the three points, so some marked
block contains them, and their types must lie on one line.
Fix distinct \(a\in A,b'\in B\). Every member of \(C\) lies on the
line through \(a,b'\), including any equal to \(a\) or \(b'\).
Choosing a member of \(C\) different from \(b'\) forces all of \(A\)
onto this line. Choosing one different from \(a\) does the same for
\(B\). Thus at least twelve distinct omitted points belong to three
types containing only six selected points. This contradiction proves
the remaining case of Theorem~\ref{main}.\hfill\(\square\)

\section*{Acknowledgement}
OpenAI ChatGPT and Codex developed the argument, performed arithmetic
checks, and drafted the text under the author's direction. The proof uses
no computer enumeration.

\end{document}